\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.15in,textheight=8.80in,centering,headsep=15pt]{geometry}
\usepackage{amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[dvipsnames]{xcolor}
\definecolor{link}{RGB}{12,67,91}
\usepackage[colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,pdfencoding=auto,
  pdftitle={The additive energy of arbitrary sets of squares},pdfauthor={Huimin Zheng}]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{inputthm}[theorem]{Arithmetic input}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\A}{\mathbb A}

\newcommand{\eps}{\varepsilon}
\newcommand{\sq}[1]{#1^{(2)}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\OO}{\mathcal O}
\newcommand{\XX}{\mathcal X}
\newcommand{\topc}{\textup{(T)}}
\newcommand{\diff}{\mathrm d}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}
\title[The additive energy of squares]{The additive energy of arbitrary sets of squares}
\author{Huimin Zheng}
\date{}
\begin{document}
\begin{abstract}
Using the Lang clause of the uniform Bombieri--Lang theorem of
Alp\"oge, Anonymous and Claude, we prove that every set of $N$ squares
in a number field of degree at most $D$ has additive energy
$O_{D,\eps}(N^{2+\eps})$. The bound is independent of the heights of
the elements. This gives an affirmative answer to a question of
Mei-Chu Chang. We count chains in which each consecutive triple
$a,b,c$ satisfies a square condition on $a-b+c$. On fixing the first
and last two entries, a pluricanonical tensor controls the resulting
cover. A contraction along parameter directions puts all
positive-dimensional exceptional members into a single proper closed
locus in the space of entire chains.
\end{abstract}
\maketitle

\section{Introduction}

For a nonempty finite set $A\subset\C$, put
\[
 E(A)=\#\{(a,b,c,d)\in A^4:a+b=c+d\},\qquad N=|A|.
\]
The two ways to permute a pair give $E(A)\ge 2N^2-N$. Chang
\cite[(1.3)]{Chang} asked, in an equivalent fourth-moment formulation,
whether $E(A)\ll_\eps N^{2+\eps}$ for every $\eps>0$, uniformly
over all finite sets of integer squares. The formulation in
terms of energy is Conjecture~4 of Cilleruelo and Granville \cite{CG}.

\begin{theorem}\label{th:main}
Fix a positive integer $D$. Suppose that $F\subset\C$ is a subfield
with $[F:\Q(T)]\le D$ for some algebraically independent set $T$
over $\Q$ in $F$. Write $\sq F=\{u^2:u\in F\}$. If $A\subset\sq F$,
then for every integer $k\ge 2$,
\begin{equation}\label{eq:exp}
                    E(A)\ll_{D,k}N^{2+2/(k+2)}.
\end{equation}
In particular $E(A)\ll_{D,\eps}N^{2+\eps}$ for every $\eps>0$.
\end{theorem}

Taking $T=\varnothing$ gives uniformity over number fields of degree
at most $D$. In particular, for integer squares the constant depends
only on $\eps$. To see the connection with Chang's question, put
$\mathrm e(t)=\exp(2\pi i t)$. For distinct integers $n_1,\dots,n_h$
and $A=\{n_j^2:1\le j\le h\}$, orthogonality gives
\[
  \int_0^1\left|\sum_{j=1}^h\mathrm e(n_j^2 t)\right|^4\,\diff t
     \le 16E(A)\ll_\eps h^{2+4\eps}.
\]
Indeed a square frequency occurs at most twice. Taking fourth roots
gives the bound $O_\eps(h^{1/2+\eps})$.

The distinction between cardinality and frequency range matters here.
For the first $M$ squares, see Demeter \cite{Dem}, Lewko \cite{Lewko}
and Wang and Xiong
\cite{WX} for weighted fourth-moment estimates. In particular
\cite[Theorem 1.1]{WX} gives $E(A)\ll N^2\log(2M)$ in that range.
There is no restriction on $M$ in terms of $N$ in
Theorem~\ref{th:main}. Our argument gives no logarithmic bound in
terms of $N$ and does not settle Rudin's $\Lambda(p)$ problem.

For a height-independent saving over the cubic bound see Sanders
\cite[Theorem 11.7 in the arXiv version]{San}. Under Bombieri--Lang,
Cilleruelo and Granville \cite[Theorem 2]{CG} obtained the exponent
$8/3$ via curves. See also \cite{SS} and the withdrawn note
\cite{Ald}. We use \cite{AAC} in the precise form of
Arithmetic input~\ref{th:arith}, in dimension growing with $k$.

The Elekes--R\'onyai project \cite{ER} also uses the Lang clause
and a common exceptional polynomial to count by boundary values.
Its image-size theorem excludes $x^2+y^2$ by additivity.

\section{Counting chains}\label{sec:chain}

Fix $k\ge2$. Write the entries of a chain as $z_1,\dots,z_{k+4}$
and separate the four boundary entries from the $k$ internal ones,
\[
 s=(z_1,z_2,z_{k+3},z_{k+4}),\qquad x_i=z_{i+2}\quad(1\le i\le k).
\]
Consider the $2k+2$ forms
\begin{equation}\label{eq:forms}
 x_1,\dots,x_k,\qquad
 g_j=z_j-z_{j+1}+z_{j+2}\quad(1\le j\le k+2).
\end{equation}
Denote the list by $(l_e)_e$. Each entry is affine linear in $x$ for
fixed $s$. The following proposition will be proved in
Section~\ref{sec:forms}.

\begin{proposition}\label{prop:chains}
There exist $B=B(D,k)$ and a nonzero polynomial
$P\in\C[z_1,\dots,z_{k+4}]$, depending only on $D,k$, such that
for every $F$ as in Theorem~\ref{th:main} and every $s\in\C^4$,
\begin{equation}\label{eq:chain}
 \#\{x\in\C^k:P(s,x)\ne0,\ l_e(s,x)\in\sq F\text{ for all }e\}\le B .
\end{equation}
Here $P(s,x)$ uses the indicated order of the chain entries.
\end{proposition}

The polynomial may vanish identically on a particular boundary
fiber. It is crucial that a single $P$ works for all boundaries.

\begin{proof}[Proof of Theorem~\ref{th:main} from Proposition~\ref{prop:chains}]
There are $E=E(A)$ ordered triples in
\[
       \mathcal T=\{(a,b,c)\in A^3:a-b+c\in A\}.
\]
Writing $d=a-b+c$, the map $(a,b,c)\mapsto(b,c,d)$ permutes
$\mathcal T$ and its fourth power is the identity. Put
$\delta=E/(8N^2)$. Whenever an ordered pair occurs as the first two
entries of a positive number less than $\delta$ of the remaining
triples, remove those triples and their entire orbits. Each ordered
pair triggers deletion at most once. At most $4\delta N^2=E/2$
triples are removed. In the invariant set $\mathcal T'$ that remains,
every triple $(a,b,c)$ has at least $\delta$ possible successors
$(b,c,u)$. Indeed $(b,c,d)$ still belongs to $\mathcal T'$.
Repeated entries are allowed.

Put $L=\deg P$. If $\delta\le 2L$, then $E\le16LN^2$, so assume
$\delta>2L$. Starting with $P_{k+4}=P$, choose $P_{j-1}$ to be a
nonzero coefficient of $P_j$ as a polynomial in $z_j$, down to
$P_3$. Each has degree at most $L$. At most $LN^2$ triples of $A^3$
are zeros of $P_3$, by the polynomial grid bound. Recall that this
bound follows by induction on the number of variables, separating
the zeros of the leading coefficient in the last variable and using
the univariate bound on the other fibers.

There are at least $E/4$ initial triples in $\mathcal T'$ with
$P_3\ne0$. Once $P_{j-1}\ne0$ on the chosen prefix, the polynomial
$P_j$ in $z_j$ has at most $L$ roots. Thus at each of the $k+1$
extensions there are at least $\delta/2$ choices that keep the new
triple in $\mathcal T'$ and the new coefficient nonzero. Every chain
so obtained satisfies all the square conditions in
\eqref{eq:forms}. Grouping the finished chains by the four boundary
entries and applying \eqref{eq:chain} gives
\[
    \frac E4\left(\frac{E}{16N^2}\right)^{k+1}\le BN^4,
    \qquad E^{k+2}\ll_k B N^{2k+6}.
\]
This is \eqref{eq:exp}. For the last assertion fix $k$ with
$2/(k+2)\le\eps$ before varying $A$.
\end{proof}

\clearpage
\section{A common exceptional locus}\label{sec:family}

We work over $\C$ and take varieties with their reduced structure.
For an irreducible variety $Z$ of dimension $r>0$, consider the
following condition \topc. On some smooth projective birational
model $V$ of $Z$ there are an integer $m\ge1$, a nonzero section
$\eta\in H^0(V,K_V^{\otimes m})$ and a transcendence basis
$t_1,\dots,t_r$ of $\C(V)/\C$ such that every $t_i\eta$ is regular
on $V$. Here $K_V=\Omega_V^r$.

\begin{inputthm}[Consequence of \cite{AAC}]\label{th:arith}
Let $n,\sigma$ be positive integers with $\sigma\ge\max(n,D)$.
If $X\subset\A^n$ is cut
out set-theoretically by polynomials of total degree at most $\sigma$,
then for every field $F$ as in Theorem~\ref{th:main}, the set
$X\cap F^n$ is covered by at most $B=B(\sigma)$ irreducible closed
subvarieties $Z\subset X$. Each $Z$ is itself cut out in $\A^n$
by polynomials of total degree at most $B$. No positive-dimensional
member of the cover satisfies \topc. Coefficients of the equations
are allowed to be complex.
\end{inputthm}

\begin{proof}[Derivation from the cited statement]
We use the \texttt{Lang} clause of Project~04 in \cite{AAC}.
See
\texttt{Statements/}\allowbreak\texttt{UniformBombieriLang.lean},
lines 86--92. Its
bound is $B=\operatorname{ack}(23,\sigma+1)$. The predicates
\texttt{Irred}, \texttt{CutOutInWeight} and \texttt{points}
give the stated cover and degree conventions. The remaining
assertion follows from the exclusion of \texttt{Dominates} for
every index. We spell this out to specify the precise geometric
input.

Suppose $Z$ satisfies \topc. Put $K=\C(Z)=\C(V)$ and write
\[
    \eta=h(\diff t_1\wedge\cdots\wedge\diff t_r)^{\otimes m}.
\]
The field $K$ is finitely generated, and the dual derivations
$D_i$ with $D_i t_j=\delta_{ij}$ exist by separability.
Let $O$ be any discrete valuation ring of $K$ containing $\C$.
Properness gives a center $v$ on $V$, with $\OO_{V,v}\subset O$.
Choose $u_1,\dots,u_r$ in this local ring whose differentials
form a basis of $\Omega^1_{V/\C,v}$. This is possible since exact
differentials generate this free module and one can first choose
a basis modulo its maximal ideal. Expanding the regular tensors
in this basis gives
\[
      h=a\det(D_i u_j)^m,\qquad
      ht_b=a_b\det(D_i u_j)^m,\qquad a,a_b\in\OO_{V,v}\subset O .
\]
Thus the predicate \texttt{Regular} holds for $h$ and all $ht_b$,
including for valuations centered in higher codimension. This
verifies \texttt{GeneralType} for $K$ (lines 42--48). In
\texttt{Dominates} (lines 69--72), take the index $n$, the generic
coordinate tuple of $Z$ in $K$, the coordinate polynomials as
numerators, and $1$ as denominator. Evaluation has kernel the
vanishing ideal of $Z$ and the coordinates generate the full
intermediate field $K\ne\C$, a contradiction.
\end{proof}

\begin{remark}
The proof entry in \texttt{Statements/}\allowbreak\texttt{UniformBombieriLangProved.lean},
lines 18--22, uses \texttt{w395926.v551462} for this clause, defined
in \texttt{P/M99965.lean}, line 5. The verification record \cite{MIT}
concerns the arithmetic source theorem. The argument in this paper
is a mathematical deduction from it.
\end{remark}

We now pass from fiberwise covers to one exceptional locus.

\begin{lemma}\label{lem:sweep}
Let $S$ be a nonempty open subset of $\A^a$ and let
$\XX\subset S\times\A^n$ be closed. Suppose that the projection
$(s,\xi)\mapsto(s,x)$ to $S\times\A^d$, given by $d$ of the
fiber coordinates, is finite. Write $X_s$ for the fiber at $s$.
Fix an integer $m\ge1$ and a rational function $G\in\C(S\times\A^d)^\times$
whose restriction to each $\{s\}\times\A^d$ is defined and nonzero
at its generic point. Suppose the following holds for every $s\in S$.

For each rational map from a smooth irreducible $W$ to $X_s$
such that $x_1,\dots,x_d$ are algebraically independent on $W$, the tensors
\begin{equation}\label{eq:tensor}
 \omega_s=G(s,x)(\diff x_1\wedge\cdots\wedge\diff x_d)^{\otimes m},
 \qquad x_i\omega_s\quad (1\le i\le d)
\end{equation}
are regular sections of $(\bigwedge^d\Omega_W^1)^{\otimes m}$.

Fix $B\ge1$. The images $(s,x(Z))$ of all positive-dimensional
irreducible closed $Z\subset X_s$ failing \topc\ and cut out in
$\A^n$ in degree at most $B$, as $s$ varies, lie in a proper
closed subset of $S\times\A^d$.
\end{lemma}

\begin{proof}
\textit{Keeping track of actual members.}
Put $b=\binom{n+B}{n}$. By taking a basis of the linear span
of the defining equations and padding with zeros, each $Z$
can be specified by a list of $b$ polynomials of degree at most
$B$. Let $M$ be the affine space of such lists. Among parameters
$p=(s,\mathbf f)\in S\times M$, mark those for which the common
zero set of the list is one of the indicated $Z$, denoted by
$Z_p$. Consider the set
\[
   I=\{(p,\xi):p\text{ is marked},\ \xi\in Z_p\}
       \subset (S\times M)\times\A^n,
   \qquad C=\overline I .
\]
We make no constructibility assumption on the set of marked
parameters. For every marked $p$ the reduced fiber of $C$ over
$p$ is exactly $Z_p$. Indeed it contains $Z_p$ by definition,
and the universal equations $\mathbf f(\xi)=0$ vanish on $C$.
Also $(s,\xi)\in\XX$ throughout $C$.

Suppose the union in the lemma is dense. Some irreducible
component $U$ of $C$ dominates $S\times\A^d$. Let $P$ be the
closure of the image of $U$ in $S\times M$. Then $P$ dominates
$S$. Take the closure of $U$ in $P\times\mathbb P^n$ and a
projective resolution of this closure in characteristic zero
\cite{Hir}. This gives a smooth irreducible $Y$ with a projective
morphism $f:Y\to P$. After restricting $P$ to a dense open, both
$P\to S$ and $Y\to P$ are smooth. For the first morphism use its
smooth locus in $P$. For the second apply generic smoothness
\cite[III, Corollary 10.7]{Har} over the smooth base thus obtained.
In particular the entire fibers of $f$ over this open are smooth
and projective.

There is a nonempty common open chart of $Y$ and $U$ avoiding the
other components of $C$. Shrink the chart so that $G(s,x)$ is
regular and nonzero and the differential of $(s,x)$ has rank
$a+d$. This is possible by dominance in characteristic zero.
The chart on $U$ is open in $C$ and hence meets $I$. Choose such
a point, denoting its lift by $y$, its marked parameter by
$p=f(y)$ and the image of $p$ in $S$ by $s$.

\medskip
\noindent\textit{Two ranks on one fiber.}
Let $V$ be the connected component of $Y_p=f^{-1}(p)$ containing
$y$. It is smooth, projective and irreducible. Its part in the
common chart is isomorphic to a nonempty open subset of $Z_p$,
by the reduced-fiber equality and openness of the component in
$Y_p$. Thus $V$ is birational to $Z_p$ and $r=\dim V>0$.
Let $W$ be the connected component containing $V$ in the fiber
of $Y\to S$ over $s$. It is smooth and irreducible and has
a rational map to $X_s$ on the chart. The full rank of $(s,x)$
gives $\rk(\diff x|_{T_yW})=d$, so $x$ is dominant on $W$.
Since $Z_p$ is finite over its image in the $x$-space, in
characteristic zero we may move $y$ inside the same open subset
of $V$ to ensure
\[
      \rk(\diff x|_{T_yV})=r,\qquad \rk(\diff x|_{T_yW})=d .
\]

\noindent\textit{Contraction on the complete fiber.}
Writing $P_s$ for the fiber of $P\to S$, smoothness gives on $V$
the exact sequence
\[
  0\longrightarrow T_V\longrightarrow T_W|_V
    \longrightarrow T_pP_s\otimes_{\C}\OO_V\longrightarrow0 .
\]
Choose $d-r$ vectors in $T_yW$ whose images under $\diff x$
complement $\diff x(T_yV)$. Project them to $T_pP_s$ and lift the
resulting constant sections locally along $V$. Inserting the lifts
into the first $d-r$ slots of a $d$-form and restricting the
remaining slots to $T_V$ defines a global bundle map
\[
                         (\Omega_W^d)|_V\longrightarrow K_V .
\]
Indeed changing a lift contributes a term with $r+1$ vectors
tangent to $V$ in an alternating form, and this term vanishes.
For $d=r$ simply restrict the form.

The $m$-fold tensor power of this map sends $\omega_s$ to a regular
section $\eta$ nonzero at $y$, by the two ranks and $G(s,x)(y)\ne0$.
The images of $x_i\omega_s$ extend $(x_i|_V)\eta$ from the chart
to all of $V$. Some $r$ of the $x_i|_V$ form a transcendence
basis. Thus $Z_p$ satisfies \topc, a contradiction.
\end{proof}

\section{The square-root cover}\label{sec:forms}

Let $\XX$ be given over $\A^4$ by the equations
\begin{equation}\label{eq:cover}
                    y_e^2=l_e(s,x)\qquad(1\le e\le 2k+2)
\end{equation}
with $l_e$ from \eqref{eq:forms}. The fiber coordinates are $x,y$
and the projection to $(s,x)$ is finite, since the equations are
monic in the $y_e$. We shall apply Lemma~\ref{lem:sweep} with
$d=k$, $m=2$ and
\[
                       G(s,x)=\prod_e l_e(s,x)^{-1}.
\]
The proof uses two rank estimates. One treats simultaneous zeros
at finite values. The other treats all possible cancellations among
leading terms at poles.

\begin{lemma}\label{lem:rank}
Let $u_e$ be the linear part of $l_e$ in $x$ and let $\rho(J)$
be the rank of the rows $u_e$ for $e\in J$.
\begin{enumerate}
\item For $s$ outside a fixed finite union of proper hyperplanes in
$\A^4$, any nonempty $J$ for which $l_e(s,x)=0$ for $e\in J$
is consistent satisfies
\begin{equation}\label{eq:zero}
                         |J|\le 2\rho(J)-1 .
\end{equation}
\item For every linear subspace $V\subset\C^k$ of dimension $q>0$,
\begin{equation}\label{eq:pole}
                    \#\{e:u_e|_V\ne0\}\ge2q+2 .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For each $J$, first compare $\rho(J)$ with the rank of the full
linear forms in all $k+4$ variables $z$. If the latter is larger,
some linear combination eliminates $x$ and gives a nonzero
linear form in $s$. Consistency forces $s$ into its hyperplane.
Excluding one such hyperplane for each offending $J$ leaves the
two ranks equal for every consistent $J$.

In the full variables the coordinate rows are independent, and
the triple rows are separately independent by their distinct
leading positions. Hence $|J|\le 2\rho(J)$. Equality would make
both classes bases of the same $\rho(J)$-dimensional coordinate
subspace. But the supports of any $\rho(J)>0$ distinct triple
rows have union of size at least $\rho(J)+2$, since they are
three-term intervals with distinct starting positions. This
proves \eqref{eq:zero}.

For \eqref{eq:pole} set the four boundary entries to zero and let
$L:\C^k\to\C^{k+2}$ be the map defined by the triple rows.
If the first and last nonzero coordinates of $v$ occur at $i,h$,
then $L(v)_i$ and $L(v)_{h+2}$ are both nonzero. Thus $L$ is
injective and its image contains no vector of support size one.
For a subspace, count a coordinate in its support if it does not
vanish identically there. The support of $L(V)$ has size at least
$q+1$, since a $q$-dimensional subspace supported on $q$ positions
is the entire corresponding coordinate subspace. If $V$ itself
has support size at least $q+1$, we are done. Otherwise $V$ is a
coordinate subspace on a set $I$ of $q$ positions, and the support
of $L(V)$ is $I+\{0,1,2\}$, of size at least $q+2$.
\end{proof}

\begin{lemma}\label{lem:regular}
For $s$ in the open set of Lemma~\ref{lem:rank}, the tensors
$\omega_s$ and $x_i\omega_s$ of \eqref{eq:tensor}, with
$G=\prod_e l_e^{-1}$, $d=k$ and $m=2$, satisfy the regularity
hypothesis of Lemma~\ref{lem:sweep}.
\end{lemma}

\begin{proof}
Fix $s$ and a smooth irreducible $W$ as in that hypothesis. All
forms $l_e$ are nonconstant on $W$ since $x$ is dominant.
At a prime divisor of $W$, write $v$ for its order function and
$w_e=v(l_e)$. All $w_e$ are even by \eqref{eq:cover}.
Read the rows $u_e$ in nonincreasing order of $w_e$, keeping a
row whenever it increases the rank. This yields a basis $J_0$,
since the coordinate rows are present. In every initial segment
the number of retained rows is the rank of the segment.

Let $\pi$ be a uniformizer and write $l_e=\pi^{w_e}U_e$, with
$U_e$ a unit. Even for negative $w_e$ we have
\[
             \diff l_e=\pi^{w_e}
                   (\diff U_e+w_e U_e\,\diff\pi/\pi).
\]
Wedging over $J_0$ keeps at most one factor $\diff\pi/\pi$ in
each term. Since $s$ is fixed, this wedge is a nonzero constant
multiple of $\diff x_1\wedge\cdots\wedge\diff x_k$. Thus
\begin{equation}\label{eq:order}
 v(\omega_s)\ge Q-2,\qquad
 Q=2\sum_{e\in J_0}w_e-\sum_e w_e .
\end{equation}
For a tensor the order is the minimum order of its coefficients
in a local frame. This computation works also for $\dim W>k$.

For positive integers $t$, put
\[
  J_t^+=\{e:w_e\ge t\},\quad D_t=\{e:w_e\le-t\},\qquad
  q_t=k-\rho(D_t^{\,c}).
\]
Both $J_t^+$ and $D_t^{\,c}$ are initial segments. Counting each
integer weight one level at a time gives the exact identity
\begin{equation}\label{eq:layers}
 Q=\sum_{t\ge1}\big(2\rho(J_t^+)-|J_t^+|\big)
       +\sum_{t\ge1}\big(|D_t|-2q_t\big).
\end{equation}
Whenever $J_t^+$ is nonempty, its affine equations are consistent.
Otherwise some constant linear combination of these $l_e$ is $1$,
impossible since they all have positive order. By \eqref{eq:zero},
each such level contributes at least one. If there is any positive
weight there are at least two such levels by evenness.

Put $a=\max(0,\max_i(-v(x_i)))$. The nonempty $D_t$ are precisely
those for $1\le t\le a$, by affine linearity and the presence of
all coordinate rows. For each such $t$ we have $q_t>0$. Indeed,
if the rows outside $D_t$ spanned the dual space, every $x_i$
would be a constant linear combination of their affine forms and
$1$, hence of order greater than $-t$. On the common kernel of
those rows, of dimension $q_t$, only rows in $D_t$ can be nonzero.
By \eqref{eq:pole}, $|D_t|\ge 2q_t+2$. Thus the second sum in
\eqref{eq:layers} is at least $2a$.

If $a>0$, evenness gives $a\ge2$, so \eqref{eq:order} gives
$v(\omega_s)\ge2a-2\ge a$. This also pays for multiplication by
any $x_i$. If $a=0$ and some weight is positive, the first sum in
\eqref{eq:layers} is at least two, which suffices. When all weights
are zero, the $x_i$ and the denominator are units and regularity
is immediate. This proves regularity in codimension one. The
tensors are regular everywhere since their bundle is locally free
on the smooth variety $W$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:chains}]
Apply Arithmetic input~\ref{th:arith} to \eqref{eq:cover} with
$\sigma=\max(D,3k+2)$, since there are $3k+2$ fiber coordinates
and all the equations have degree at most two. Use the resulting
$B$ in Lemma~\ref{lem:sweep} on the open set of
Lemma~\ref{lem:rank}, with regularity supplied by
Lemma~\ref{lem:regular}. Take a nonzero polynomial vanishing on
the closure in $\A^{4+k}$ of the exceptional images, and multiply
it by the defining forms of the excluded boundary hyperplanes.
The result is a nonzero polynomial $P$ independent of $F$.

Whenever all $l_e(s,x)$ are in $\sq F$, so are the $x_i$.
Thus there is a lift $(x,y)\in X_s\cap F^{3k+2}$.
If $P(s,x)\ne0$, no positive-dimensional member
of the arithmetic cover can contain this lift. Each irreducible
zero-dimensional member is a single point, so there are at most
$B$ possible $x$. This proves \eqref{eq:chain}.
\end{proof}

\clearpage
\section{Consequences}\label{sec:cor}

The next two deductions, corresponding to Conjectures 5 and 8 of
\cite{CG}, follow \cite[Theorems 4 and 8]{CG}. We retain uniformity
in the field as in Theorem~\ref{th:main}.

\begin{corollary}
Under the hypotheses of Theorem~\ref{th:main},
\[
                    |A+A|,\ |A-A|\gg_{D,\eps}N^{2-\eps}.
\]
\end{corollary}
\begin{proof}
For either sign, the sum of the squared representation counts is
$E(A)$. Thus $N^4\le |A\pm A|E(A)$ by Cauchy--Schwarz.
\end{proof}

\begin{corollary}
Let $F$ be as in Theorem~\ref{th:main} and let $H\subset F^2$
be finite and nonempty. Write $U,V,W$ for the sets of values
of $a+b,a-b,ab$, respectively, on $H$. Then
\[
                    |U|\,|V|\,|W|\gg_{D,\eps}|H|^{2-\eps}.
\]
\end{corollary}
\begin{proof}
Put $X=\{u^2:u\in U\}$ and $Y=\{v^2:v\in V\}$. Each pair
$((a+b)^2,(a-b)^2)$ has at most four preimages in $H$, and
the difference of its entries is $4ab$. Write $r_X(t)$ for
the number of ordered pairs in $X^2$ of difference $t$, and
similarly for $Y$. Counting pairs of edges with equal product gives
\[
 \frac{|H|^2}{|W|}
   \le 16\sum_t r_X(t)r_Y(t)
   \le 16\sqrt{E(X)E(Y)}
   \ll_{D,\eps}|U|\,|V|\,|H|^\eps ,
\]
where the last step uses $|X|,|Y|\le |H|$.
\end{proof}

\medskip
\noindent\textbf{AI assistance.}
OpenAI's Codex was used extensively to develop the argument,
draft the text, search the literature and check the proofs.
Separate AI-assisted reviews examined the parameter argument and
the chain count. These checks do not constitute independent peer
review or a formal verification of this paper.


\begin{thebibliography}{99}
\bibitem{AAC}
L. Alp\"oge, Anonymous and Claude,
\emph{Lean proofs of arithmetic statements}, December 2026,
\href{https://math.mit.edu/~drew/alpoge-anon-claude/source/index.html}{source archive at MIT},
Project 04, \texttt{UniformBombieriLang.Statement}.

\bibitem{Ald}
F. Alderliefste, \emph{Alp\"oge's Erd\H os--Szemer\'edi theorem
gives, for large finite sets $A$ in number fields of bounded degree,
$|A+AA|,|A(A+A)|\ge |A|^{2-\eps}$, and his curve count proves the
Alon--Angel--Benjamini--Lubetzky square-sum conjecture},
\href{https://hexagonmath.org/2612.00884v1}{Hexagon 2612.00884v1}
(2026), withdrawn.

\bibitem{Chang}
M.-C. Chang, \href{https://doi.org/10.1016/S0022-1236(03)00073-9}{On
problems of Erd\H os and Rudin}, J. Funct. Anal. \textbf{207}
(2004), 444--460.

\bibitem{CG}
J. Cilleruelo and A. Granville,
\href{https://dms.umontreal.ca/~andrew/PDF/Conjavi.pdf}{Lattice
points on circles, squares in arithmetic progressions and sumsets
of squares}, authors' revised version, 22 pp. Earlier version
\arx{math/0608109}. Numbering here follows the revised version.

\bibitem{Dem}
C. Demeter, Sharp $\Lambda(4)$ for squares,
\arx{2612.12411} (2026).

\bibitem{ER}
\emph{Elekes--R\'onyai over number fields},
\href{https://github.com/yewensun/elekes-ronyai-lean/tree/a3f9f34837a31b0638b2b85bc2d8c6652111c561}{\texttt{yewensun/elekes-ronyai-lean}},
commit \texttt{a3f9f348}, 2026. See the target in
\texttt{external/Expected.lean} and the files
\texttt{Boundary.lean}, \texttt{Moving.lean} and
\texttt{Program.lean} in \texttt{ER/NF}.

\bibitem{Har}
R. Hartshorne, \emph{Algebraic Geometry},
Graduate Texts in Mathematics \textbf{52}, Springer, 1977.

\bibitem{Hir}
H. Hironaka, Resolution of singularities of an algebraic variety over a
field of characteristic zero, I, II, Ann. of Math. (2) \textbf{79}
(1964), 109--326.

\bibitem{Lewko}
M. Lewko, The $\Lambda(4)$ constant of the squares,
\arx{2612.14190} (2026).

\bibitem{San}
T. Sanders, On the Bogolyubov--Ruzsa lemma, Anal. PDE \textbf{5}
(2012), 627--655. See also \arx{1011.0107}.

\bibitem{SS}
I. D. Shkredov and J. Solymosi,
The uniformity conjecture in additive combinatorics,
\arx{2005.11559} (2020).

\bibitem{MIT}
A. V. Sutherland, \href{https://math.mit.edu/~drew/alpoge-anon-claude/}{Verification
of the Alp\"oge--Anonymous--Claude Lean proofs},
\href{https://math.mit.edu/~drew/alpoge-anon-claude/project-04/index.html\#UniformBombieriLangProved}{Project 04 verification record},
MIT, December 2026.

\bibitem{WX}
M. Wang and Y. Xiong, Fourth moments of trigonometric polynomials
with square frequencies, \arx{2612.14403} (2026).
\end{thebibliography}
\end{document}